\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\one}{\mathbf 1}
\title{Ergodic--martingale paraproducts: convergence, simultaneous lengths and critical weights}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the almost-sure convergence in Kova\v c and Stip\v ci\'c's Problem 2. Fixed nondecreasing averaging lengths need not be lacunary, and the estimates hold for two commuting ergodic averages as well as for an ergodic average and a commuting reverse martingale. The bounds are uniform in the lengths and include jump and $r$-variation estimates in a quasi-Banach output range. The proof uses a weighted conditional rectangle inequality for commuting conditional expectations and a dyadic comparison whose errors have summable square-function norms. We also classify dyadic perturbation widths permitting a common convergence set, construct noncommuting counterexamples, and obtain the sharp logarithmic threshold for monotone weights.
\end{abstract}

\section{Statements}
All expectations are on a probability space unless a counting measure is specified. Put
\[
 P_m=\sum_{k<m}U_k(V_{k+1}-V_k),\qquad
 Q_m=\sum_{k<m}(U_{k+1}-U_k)V_{k+1}.
\]
Thus $P_m+Q_m=U_mV_m-U_0V_0$. For a finite scalar sequence $Z$ let
\[
 K_M(Z)=M^{-1/2}\sup_{\#\mathcal I\le M}
           \sum_{[a,b]\in\mathcal I}|Z_b-Z_a|,\qquad
 W(Z)=\sup_{M\ge1}K_M(Z),
\]
where the intervals have disjoint interiors and integer endpoints. Let $N_\lambda$ be the largest number of such increments strictly exceeding $\lambda$ in absolute value, and let $V^r$ denote the ordinary $r$-variation seminorm. Write $A_N^Tf=N^{-1}\sum_{j=0}^{N-1}f\circ T^j$.

\begin{theorem}\label{thm:main}
Suppose $1<p,q<\infty$, $1/s=1/p+1/q>1/2$, and $r>2$. Let $U_k=A_{N_k}^T f$, where $T$ is measure preserving and $(N_k)$ is any fixed nondecreasing sequence of positive integers. Either let $V_k=Y_k g$, where the conditional expectations $Y_k$ decrease and commute with composition by $T$, or let $V_k=A_{M_k}^Sg$, where $S$ commutes with $T$ and $(M_k)$ is any other fixed nondecreasing sequence of positive integers. For $Z=P,Q$ one has
\[
 \sup_M\|K_M(Z)\|_s+
 \sup_{\lambda>0}\|\lambda\sqrt{N_\lambda(Z)}\|_s
 +\|V^r(Z)\|_s\lesssim_{p,q,r}\|f\|_p\|g\|_q.
\]
Both sums converge almost surely and in $L^s$. In particular, for bounded inputs and $N_k=\lfloor a^k\rfloor$ with each fixed $a>1$, the first case answers \cite[Problem~2]{KS}. No common exceptional set over all choices of $a$ is asserted. The double averages in \cite[Problem~3]{KS} are different operators.
\end{theorem}

\begin{theorem}\label{thm:mart}
The same estimates hold when $U_k=X_kF$ and $V_k=Y_kG$ are conditional expectations for two decreasing filtrations, with each $X_i$ commuting with each $Y_j$. They also hold for two increasing filtrations under the same commutation assumption.
\end{theorem}

\section{The conditional rectangle}
Denote an expectation and its sigma field by the same symbol. If $X,Y$ commute, then $C=XY$ is expectation onto their intersection. For an $X$-measurable $u$, $Yu=Cu$, so $X$ and $Y$ are independent given $C$. Given a value $c$ of the common information, write their remaining coordinates as $a,b$, respectively. Use $f_c(a,b)=\E(F\mid X\vee Y)$ and $h_c(a,b)=\E(H\mid X\vee Y)$, and define
\[
 B(X,Y;F,H\mid c)=
 \E_{a,a',b,b'} h_c(a,b)h_c(a',b)f_c(a,b')f_c(a',b').
\]
Here all four samples are conditionally independent. This is the squared norm of $K_c(b,b')=\E_a[h_c(a,b)f_c(a,b')]$ and lies between $0$ and $C(F^2)C(H^2)$. This construction applies on arbitrary probability spaces: for finitely many steps, generate a countable sigma field by the input and multiplier functions, and repeatedly adjoin the conditional expectations (for all operators in use) of indicators of a countable generating algebra. The resulting sigma field is invariant under those expectations by simple-function approximation. The restricted ranges are countably generated modulo null sets, and regular conditional laws on a standard Borel model of these countably many functions suffice.

\begin{lemma}\label{lem:rectangle}
If $Y'\subseteq Y$ and $X$ commutes with both, with $C'=XY'$, then
\[
 C'B(X,Y;F,H\mid C)-B(X,Y';F,H\mid C')
 \ge C'|(Y-Y')(HXF)|^2 .
\]
If $X'\subseteq X$ and $Y$ commutes with both, the absolute horizontal difference is bounded by the geometric mean of the two corresponding self-differences, with pairs $(F,F)$ and $(H,H)$. Each self-difference is nonnegative.
\end{lemma}
\begin{proof}
Given the coarse common information $C'$, let $d$ be the extra information in $C$ and $b_0$ the extra information in $Y'$. These are conditionally independent, since $C\subseteq X$. Write the remainder of $Y$ as $z$, so the two $Y$-samples share $d$ and independently sample $b_0,z$ given $d$. The extra $X$-coordinate $a$ is independent of those samples given $d$. The coarse kernel is the conditional expectation of the fine kernel onto the pair $(b_0,b_0')$ and the coarse common information: condition first on $d,a,b_0,b_0'$ and average $z,z'$ separately. The difference of squares is therefore the squared norm of the projection residual. Integrating the residual in the second sample yields $(Y-Y')(HXF)$, since integrating $f_c(a,b')$ over $b'$ gives $XF$. Jensen proves the first inequality. For the horizontal direction express the rectangle instead as the inner product of the kernels $\E_b[f_c(a,b)f_c(a',b)]$ and $\E_b[h_c(a,b)h_c(a',b)]$. The same conditional projection calculation gives an inner product of two residuals. Cauchy--Schwarz gives the stated inequality.
\end{proof}

When one vertex function changes, condition on its coordinate pair. The other three functions are bounded in their conditional product by
\[
 (X|U|^2)^{1/2}(Y|V|^2)^{1/2}(C|L|^2)^{1/2}
\]
for its two neighbors and the opposite vertex. Indeed, Cauchy--Schwarz separates the opposite vertex from the product of the neighbors, whose independent remaining coordinates separate their squared averages. Conditional Jensen removes the preliminary projection onto $X\vee Y$.

\section{An estimate with a bounded number of selected intervals}
First take $p,q,h>2$ with $1/p+1/q+1/h=1$ and set $s=h/(h-1)$. We prove that $\|K_M(P)\|_s\lesssim\|F\|_p\|G\|_q$ uniformly in $M$. Work with finite sequences and bounded real functions and normalize the norms of $F,G$ and a dual function $H$ to one. Linearizing the finite supremum gives a scalar coefficient $c_k$, of absolute value at most one, constant on at most $M$ disjoint intervals and zero elsewhere (point by point); its total variation, including the first and last boundary, is at most $2M$. Denote $C_k=X_kY_k$ and put, for $U=F,G,H$ with respective exponent $u$,
\[
 R_k^X(U)=(X_k|U|^2)^{1/2},\qquad R_k^Y(U)=(Y_k|U|^2)^{1/2},\qquad
 Z_U=|U|+\max_kR_k^X(U)+\max_kR_k^Y(U).
\]
Fix $2<u_0<u$ for each $U$ and set $D_k=1+\sum_U(\max_{j\ge k}C_jZ_U^{u_0})^{u/u_0}$. Then $D_k$ is $C_k$-measurable and decreases pointwise; Doob's inequality twice gives $\E D_0\lesssim1$. In particular $C_k|U|^2\le D_k^{2/u}$.

For $A_k=\max_{j\ge k}R_j^X(U)$, $B_k=\max_{j\ge k}R_j^Y(V)$ and $1<t<\min(u_0,v_0)$, one has
\begin{equation}\label{eq:neg}
 \left\|\max_k D_k^{\gamma}A_k B_k\right\|_t\lesssim1,\qquad
 \gamma=1/t-1/u-1/v.
\end{equation}
When $\gamma\ge0$ this is H\"older. Otherwise, telescope $A_j^tB_j^t$ to zero after the last step; for $j\ge k$, $D_k^{t\gamma}\le D_j^{t\gamma}$. The required bound for the $t$th power is thus the sum of the expectations of
\[
 D_j^{t\gamma}\big[(A_j^t-A_{j+1}^t)B_j^t+A_{j+1}^t(B_j^t-B_{j+1}^t)\big].
\]
For the first term, condition on $C_j$ and use conditional independence to replace $B_j^t$ by $C_jB_j^t\le D_j^{t/v}$. The remaining exponent on $D_j$ is $1-t/u>0$. Summing gives at most $\E D_0^{1-t/u}A_0^t\lesssim1$. The second term is symmetric, first replacing $A_{j+1}$ by $A_j$ if needed.

Let $E_k=\{D_k>2D_{k+1}\}$ and $e_k=1-\one_{E_k}$. For $\eta>0$, pointwise $\sum_k \one_{E_k}D_k^\eta\lesssim_\eta D_0^\eta$, by the geometric drops. On the bad steps, conditional Cauchy--Schwarz and independence give
\[
 \sum_k \E\one_{E_k}|H|\,|X_kF|\,|(Y_k-Y_{k+1})G|
 \lesssim\sum_k\E\one_{E_k}D_k\lesssim1.
\]
Here the two $Y$-averages of $G$ are $Y_k$-measurable and bounded in absolute value by $Z_G$. On good steps put $F_k=e_kF$, $H_k=e_k c_kH$, and $\alpha=2/q-1=1-2/p-2/h$. By orthogonal projection of the $Y$-difference and weighted Cauchy--Schwarz, the dual pairing for the good steps is bounded by
\[
 \left(\sum_k\E D_{k+1}^{-\alpha}|(Y_k-Y_{k+1})G|^2\right)^{1/2}
 \left(\sum_k\E D_{k+1}^{\alpha}
       |(Y_k-Y_{k+1})(H_k X_kF_k)|^2\right)^{1/2}.
\]
The weights are $Y_{k+1}$-measurable. The first factor is bounded by H\"older and the martingale square-function inequality, since $-\alpha=1-2/q$.

For the second factor take the three pairs $(U,V)=(F,F),(H,H),(F,H)$. Set $\beta=1-2/u-2/v$ and abbreviate the conditional rectangle at $(X_j,Y_j)$ by $\mathcal B_j$. Then
\begin{equation}\label{eq:tel}
 \sum_k \E D_{k+1}^{\beta}
     [\mathcal B_k(U_k,V_k)-\mathcal B_{k+1}(U_k,V_k)]
 \lesssim
 \begin{cases}
   1 & (U,V)=(F,F),\\
   M & \text{otherwise}.
 \end{cases}
\end{equation}
Indeed the first boundary is $O(\E D_0)$ and the final one is nonpositive. Changing the positive weight from $D_{k+1}^{\beta}$ to $D_k^\beta$ costs $O(D_k-D_{k+1})$ after multiplication by the rectangle, because on good steps $D_k\le2D_{k+1}$ and $\mathcal B_k\le D_k^{1-\beta}$. On bad steps this rectangle vanishes. The remaining terms change the four arguments one at a time. For the changed vertex $W_0$ with exponent $w$, neighbors $U',V'$ with exponents $u',v'$, and opposite exponent $\ell$, the bound is
\[
 \E |W_0|\,b_kD_k^\gamma R_k^X(U') R_k^Y(V'),\qquad
 \gamma=\beta+1/\ell=1-1/w-1/u'-1/v'.
\]
The factor $b_k$ is bounded by $\one_{E_k}+\one_{E_{k-1}}$, plus $|c_k-c_{k-1}|$ if $W_0=H$. The multiplier-change part is $O(M)$ by \eqref{eq:neg} with $1/t=1-1/w$. For the bad-step terms use $\sum_k(\one_{E_k}+\one_{E_{k-1}})D_k^\eta\lesssim_\eta D_0^\eta$ and apply H\"older to $|W_0|D_0^\eta$ and \eqref{eq:neg} with $1/t=1-1/w-\eta$. Small $\eta>0$ is admissible since all vertex exponents exceed two. This proves \eqref{eq:tel}.

Split each diagonal step through $(X_k,Y_{k+1})$. The weight is measurable for the coarsest common field. The horizontal mixed term is bounded after summation by Cauchy--Schwarz and Lemma~\ref{lem:rectangle}, using the two self-sums in \eqref{eq:tel}: the mixed weight is the geometric mean of the two self-weights, and the self-sums bound their nonnegative horizontal parts. The vertical mixed term controls the desired square function by the other assertion of the lemma. Its sum is therefore $O(M+\sqrt M)$. Dividing the pairing estimate by $\sqrt M$ finishes the proof in this exponent region. Reversing time changes the left endpoint convention by a product of two martingale differences, whose absolute sum is bounded pointwise by the product of their square functions. Thus the conclusion holds in the increasing case as well. Absorbing a bounded predictable scalar from the common filtration into the second martingale by martingale transform proves the analog of \cite[(1.6)]{KSk} without its uniform growth condition \emph{for commuting conditional expectations only}; it does not remove that condition in their general setting.

\section{Jump bounds and extension of the exponent range}
We first record two scalar martingale inequalities. The quantity $W$ is subadditive, and
\begin{equation}\label{eq:WJ}
 \sup_{\lambda>0}\lambda\sqrt{N_\lambda(Z)}
 \le W(Z)\le 2\sup_{\lambda>0}\lambda\sqrt{N_\lambda(Z)}.
\end{equation}
For the second inequality rank the increments and bound the $j$th largest by the rightmost supremum divided by $\sqrt j$. For a real martingale $Z$, $\|W(Z)\|_u\lesssim_u\|Z_n\|_u$ for $1<u<\infty$. To see this, greedily stop each time the distance from the preceding stopped value exceeds $a$. Every interval whose increment exceeds $2a$ contains a new stop in its half-open time interval. The sum of squares of completed stopped increments plus the final unfinished one equals
\[
 \sum_{i=1}^n|dZ_i|^2+
      2\sum_{i=1}^n(Z_{i-1}-Z_{\tau(i-1)})\,dZ_i ,
\]
where $\tau(i-1)$ is the last stop by time $i-1$. The second term has norm $O_u(a\|Z_n\|_u)$ by martingale transform. On $\{W>t\}$, either $Z^*$ or the square function exceeds a fixed small multiple of $t$, or some dyadic $a\lesssim t$ gives a transform larger than a fixed multiple of $t^2$: choose $a\in(\lambda/4,\lambda/2]$ in \eqref{eq:WJ}. Markov's inequality summed over dyadic $a$ yields the weak bound at each $u$, then interpolation gives the strong bound.

More generally, for fixed intervals with disjoint interiors,
\begin{equation}\label{eq:fr}
 \left\|\left(\sum_I W(Z|_I)^2\right)^{1/2}\right\|_u
 \lesssim_u\|Z_n\|_u.
\end{equation}
At $u=2$ apply the preceding estimate on each interval after subtracting its initial value, and sum by orthogonality. Denote the left pointwise square sum by $S$ and stop the running square sum at its first crossing of $t$. Its overshoot is at most the last martingale difference in absolute value, by subadditivity applied to the single new step. On the event $S>3t$ and no overshoot greater than $t$, the post-stop martingale thus has square sum greater than $t$. The $L^2$ estimate gives
\[
 \Pp(S>3t)\le\Pp(\max|dZ_i|>t)+Ct^{-2}\E[\one_{\{S>t\}}(Z^*)^2].
\]
For $u>2$ integrate against $t^{u-1}$, apply H\"older to $\E S^{u-2}(Z^*)^2$, and use Doob's inequality. The estimate at $1<u<2$, and the weak $L^1$ bounds used below, follow by the following decomposition.

Let $L=\|Z_n\|_1$, let $b>0$, put $\tau=\inf\{i:|Z_i|>b\}$, $v_i=dZ_i\one_{\{\tau=i\}}$, and $R_i=\sum_{j\le i}\E_{j-1}|v_j|$. The initial value is treated as a constant. Decompose the differences into
\[
 (dZ_i\one_{\{i<\tau\}}+\E_{i-1}v_i)\one_{\{R_i\le b\}},
 \qquad (v_i-\E_{i-1}v_i)\one_{\{R_i\le b\}},
\]
and the remainder. The first two are martingale differences; the remainder vanishes simultaneously off a set of measure $O(L/b)$ by Doob and $\E R_n\le2L$. The second has total absolute sum of expectation at most $4L$. The first has partial sums bounded by $3b$: its actual increments stop before either crossing, and the sum of the compensators is bounded by $b$. Its terminal $L^1$ norm is $O(L)$ by stopping at the earlier crossing, subtracting the initial value and the possible single overshoot. Apply \eqref{eq:fr} at $u=2$ to the good part and use $S\le\Var_1$ for the absolute-sum part. This proves the weak $L^1$ estimate and completes \eqref{eq:fr} by interpolation. The same argument gives weak $L^1$ for $Z^*+W(Z)$, including for reverse martingales by reversal.

For the two-input estimate, the basic triangle of exponents is enlarged by weak bounds at $(1,1/q)$, $(1/p,1)$ for $p,q>2$, and at $(1,1)$, where the coordinates are inverse exponents. Indeed normalize the input norms, fix output height $t$ and write $1/c=1/a+1/b$ for the tested exponents. Decompose each $L^1$ input martingale at height $t^c$ as above, reversing time if necessary. The good martingales use the same original filtrations and have norm $O(t^{c(1-1/a_0)})$ in each replacement exponent $a_0>2$ (and similarly for the other input). Choose the replacement exponents in the basic triangle. With $1/c_0=1/a_0+1/b_0$, the good--good product has norm $O(t^{1-c/c_0})$ at exponent $c_0$, so its exceptional measure is $O(t^{-c})$. When a term includes a constant or an absolute-sum component, use, for arbitrary sequences,
\[
 W\!\left(\sum_{k<m}U_k dV_k\right)\le U^*\Var_1(V).
\]
If instead $U$ has finite absolute variation, summation by parts bounds the same quantity by $U^*W(V)+2V^*\Var_1(U)$. Weak H\"older and the scalar estimates bound these terms at the endpoint. The remainder is supported on the stated exceptional sets. This gives all the weak estimates uniformly in $M$.

For clarity, the needed interpolation yields a strong bound even when $M$ depends on the output height. The interior of the convex hull of the above points is $0<1/p,1/q<1$, $1/p+1/q>1/2$. At such a point normalize both inputs to one. At each $t>0$, split $F$ into the levels $2^it^{s/p}\le |F|<2^{i+1}t^{s/p}$, denoting the pieces by $F_i$, and similarly $G_j$. Choose positive weights $w_{ij}\asymp_\epsilon2^{-\epsilon(|i|+|j|)}$ summing to one. A weak estimate at $(1/a,1/b)$ gives the upper bound
\begin{equation}\label{eq:interp}
 t^{-s}w_{ij}^{-c}
 2^{c[(1-p/a)i+(1-q/b)j]}
 \left(\int |F_i|^p\right)^{c/a}
 \left(\int |G_j|^q\right)^{c/b}
\end{equation}
for the measure where the $(i,j)$ term exceeds $w_{ij}t$, with $1/c=1/a+1/b$. Take a finite set of known weak points surrounding the target; for each $(i,j)$ a point makes the bracket at most $-\delta(|i|+|j|)$. Discard the integral factors and sum, proving weak bounds throughout the interior. Now take a small rectangle of such points around the target, choosing its corner solely from the signs of $i,j$. Set $t=2^n$, retain the integral factors in \eqref{eq:interp}, and sum the resulting probabilities multiplied by $2^{ns}$. For fixed $i$, the sum over $n$ of the $p$-integrals is bounded since each level overlaps at most $1+\lceil p/s\rceil$ times; similarly for $G_j$. Use H\"older in $n$ with $c/a+c/b=1$. Thus
\[
 \sum_{n\in\mathbb Z}2^{ns}\Pp\{K_{M_n}(P)>2^n\}\lesssim1
\]
for arbitrary deterministic positive $M_n$. Taking $M_n=M$ gives the strong $K_M$ bound; taking $M_n=\lfloor(2^n/\lambda)^2\rfloor+1$ gives the strong fixed-width jump bound. Finally,
\[
 V^r(P)\le\sum_{\ell\ge0}2^{-\ell(1/2-1/r)}K_{2^\ell}(P)
\]
by ranking the increments in any partition. Use the $s$-power triangle inequality when $s<1$. Truncation and finite-time approximation justify the calculations for general inputs; finite sums and maxima are continuous in the output quasi-norm, and strict jump counts are lower semicontinuous. Real and imaginary parts give the complex estimates. The product formula and the scalar martingale variation estimate (which follows from \eqref{eq:WJ}) control $Q$ as well. This proves Theorem~\ref{thm:mart}.

\section{Dyadic comparison and transference}
On $\mathbb Z$, write $A_N$ for the forward average and $E_n$ for averaging on the standard dyadic intervals of length $2^n$. If $2^n\le N<2^{n+1}$, set $N^{(j)}=2^{n-j}\lfloor N/2^{n-j}\rfloor$. Then
\[
 A_N=E_n+(A_{2^n}-E_n)+\sum_{j=1}^{n}(A_{N^{(j)}}-A_{N^{(j-1)}}).
\]
At depth $j\ge1$, the nonzero coefficient has the form $D_{j,n,a}=A_{L+l}-A_L$, where $l=2^{n-j}$ and $L=2^n+2al$, $0\le a<2^{j-1}$. It occurs exactly when $N\in[L+l,L+2l)$. At depth zero use $D_{0,n}=A_{2^n}-E_n$. Consequently for nondecreasing lengths every coefficient at a fixed depth occurs on a single time interval. We claim
\begin{equation}\label{eq:sq}
 \left\|\left(\sum_c |D_{j,c}f|^2\right)^{1/2}\right\|_u
 \le b_{j,u}\|f\|_u,\qquad
 b_{j,u}\lesssim_u (j+1)2^{-\epsilon_u j}\quad(1<u<\infty)
\end{equation}
for some $\epsilon_u>0$; $c$ ranges over all coefficient indices of that depth.

For $j=0$ expand $f=\sum_{m\ge0} f_m$, $f_m=(E_m-E_{m+1})f$, in $\ell^2$. If $m<n$, only the two incomplete blocks of length $2^{m+1}$ in an interval of length $2^n$ can contribute to the average. Majorize their absolute integrals by corresponding translated fixed-length absolute averages. This bounds $\|D_{0,n}f_m\|_2$ by $C2^{m-n}\|f_m\|_2$. If $m\ge n$, the input is constant on blocks of length $2^m$, and only their last $2^n$ points can contribute to the difference; the bound is $C2^{(n-m)/2}\|f_m\|_2$. Young's inequality in the scale proves the $\ell^2$ estimate. For $j\ge1$, at frequency $|\xi|\le\pi$ the multiplier difference is at most
\[
 C\min\{2^{-j}2^n|\xi|,\ 2^{-j},\ (2^n|\xi|)^{-1}\}.
\]
For the first two bounds write $A_{L+l}-A_L$ as $l/(L+l)$ times the difference of the appended block average and $A_L$; the last is the geometric-series bound. Summing the squares over at most $2^j$ indices per $n$, split $2^n|\xi|$ at $1$ and $2^j$. The sum is $O((j+1)2^{-j})$, uniformly including $\xi=0$.

For other exponents use the dyadic Calder\'on--Zygmund decomposition, both on the square-function operator and on its adjoint (decompose the Euclidean norm for vector input). For $j\ge1$, at scale $n$ each kernel has $\ell^1$ norm $O(2^{-j})$ and total discrete variation $O(2^{-n})$; hence the sum over components of the translated kernel differences in $\ell^1$ is $O(\min\{1,H2^{j-n}\})$ for a translation of length $H$. Off distance $2H$ the terms with $2^{n+1}\le H$ vanish. The remaining sum in $n$ is $O(j+1)$. Outside a fixed dilation of a bad interval use its cancellation by subtracting the kernel at its left endpoint. The good part is bounded via the $\ell^2$ norm and the usual height bound. For $j=0$, if the bad dyadic interval has length $2^m$, terms with $n\le m$ vanish outside the dilation, and for $n>m$ the $E_n$ part vanishes everywhere by cancellation, while the translated average kernel costs $O(2^{m-n})$. The same facts hold for the adjoint ($E_n$ is self-adjoint). Thus both operators have weak $\ell^1$ bounds $O(j+1)$; interpolation with $\ell^2$ and duality prove \eqref{eq:sq}. Extra coordinates are handled by Fubini.

For the comparison of trajectories, let $R_kf=(A_{N_k}-E_{\lfloor\log_2N_k\rfloor})f$. At each depth its component $d_k$ is arranged in contiguous blocks of constant values with intervening zero intervals allowed. For any fixed family of disjoint-interior intervals,
\[
 \sum_I V^2(d|_I)^2\le4\sum_c|D_{j,c}f|^2.
\]
To check this, concatenate the interval partitions in order; omit differences internal to a constant block; bound a squared difference by twice the sum of its endpoint squares. Each block can furnish endpoints for at most two nonzero differences in this ordered list. Thus \eqref{eq:sq} and $W\le V^2$ show that $R$ satisfies \eqref{eq:fr}, and the same square functions bound its maximum. By \eqref{eq:fr} for the main reverse martingale, both estimates hold for the original average sequence too.

Let $B_k$ be a martingale or an average in the other coordinate. The contribution of a depth-$j$ block on $[a_c,b_c)$ to $\sum_{k<m}d_k(B_{k+1}-B_k)$ is the constant coefficient $D_{j,c}f$ times the increments of $B|_{[a_c,b_c]}$, extended constantly on either side. Its $W$ seminorm is consequently bounded by the sum over $c$ of $|D_{j,c}f| W(B|_{[a_c,b_c]})$. Pointwise Cauchy--Schwarz in $c$, followed by \eqref{eq:sq}, \eqref{eq:fr} and H\"older, gives the bound $O(b_{j,p}\|f\|_p\|g\|_q)$ in $L^s$. Sum in $j$, using the $\min(1,s)$ power triangle inequality. For a second average replace its error $R'_k$ after using summation by parts:
\[
 \sum_{k<m} E_{\lfloor\log_2 N_k\rfloor}f\, (R'_{k+1}-R'_k)g
 =U_m^{\rm dy}R'_mg-U_0^{\rm dy}R'_0g
 -\sum_{k<m}R'_{k+1}g\,(U_{k+1}^{\rm dy}-U_k^{\rm dy}).
\]
The last term uses the same contiguous-block argument, and the boundary terms use $W(UV)\le U^*W(V)+V^*W(U)$. Apply Theorem~\ref{thm:mart} to the dyadic main term. Counting measure can be normalized on each maximal dyadic block (products of such blocks in two coordinates); summing over blocks uses H\"older. All errors controlled in $W$ also satisfy the required $K_M$, jump and variation bounds, by \eqref{eq:WJ} and the increment ranking used above. Sums of a fixed finite number of terms preserve the jump estimate by splitting the width and assigning each jump to a term.

To transfer finite-time bounds, on $0\le x<L+R$ put $F(x,\omega)=f(T^x\omega)$ and $G(x,\omega)=g(T^x\omega)$, zero elsewhere, with $R$ the largest length under consideration. For $x<L$, the spatial average and the conditional expectation in $\omega$ give precisely the original trajectory composed with $T^x$, by the assumed commutation. Raise the bound to the $s$th power and average: measure preservation gives a factor $L$ on the left and at most $L+R$ on the right. Let $L\to\infty$. For two commuting transformations use $T^xS^y$ on the square and the factor $((L+R)/L)^2$. No inverse transformation is required. Finally let the time horizon tend to infinity by monotone convergence; finite $r$-variation gives the almost-sure Cauchy property and bounds the supremum for dominated convergence in $L^s$. The product formula gives the assertion for $Q$; the scalar $W$ estimates just proved apply to each factor. This completes Theorem~\ref{thm:main}.

\section{Simultaneous choice of lengths}\label{sec:sim}
Let $\psi\ge0$ be nondecreasing, and consider lengths satisfying
\begin{equation}\label{eq:width}
 |\log_2 N_k-k|\le\psi(k).
\end{equation}
With $U_k=A_{N_k}^Tf$, take $V_k=Y_kg$ as in Theorem~\ref{thm:main}, or $V_k=A_{2^k}^Sg$ for $ST=TS$.
\begin{theorem}\label{thm:D}
If $\psi$ is bounded, then for each $f,g\in L^2$ there is one full-measure set on which $P,Q$ converge for every length sequence satisfying \eqref{eq:width}, even without monotonicity. If $\psi(k)\to\infty$, there exist a compact abelian ergodic rotation $T$, a commuting reverse filtration $(Y_k)$, and a real continuous $f=g$ of norm at most one, such that at almost every point one can choose an increasing sequence with $N_k\le2^k$ and \eqref{eq:width} for which $P\to-\infty$ in both second-factor models ($S=T$ in the average model). Moreover $N_{k+1}/N_k\to2$ and
\[
 \sum_k|\log_2(N_{k+1}/N_k)-1|^u<\infty\qquad(u>1).
\]
In each such case $Q\to+\infty$.
\end{theorem}

For a fixed integer $d\ge\sup\psi$, the quantity
$\sum_k\sup_{|\log_2 N-k|\le d}|A_N^Tf-A_{2^k}^Tf|^2$
is integrable. For each dyadic-comparison depth a coefficient occurs in at most $2d+3$ of the bands, so \eqref{eq:sq} bounds its contribution; the two conditional expectations in the principal term differ by at most $d$ orthogonal differences. Sum depths before squaring the $L^2$ norm, then transfer. Also $\sum_k|dV_k|^2$ is integrable by the martingale square function or \eqref{eq:fr} for averages. Cauchy--Schwarz now gives an absolutely summable majorant for the difference of $P$ from its fixed dyadic baseline, valid for every admissible choice, and the first-factor differences vanish uniformly. The assertion for $Q$ follows by the product formula.

For the converse we detail the finite block. Given $B>0$ and $\epsilon>0$, on $m=2^d$ independent circle variables there exists a real mean-zero trigonometric polynomial $h$, $|h|\le1$, for which the reverse martingale $H_i$ obtained by integrating the first $i$ coordinates ($H_0=h,H_m=0$) satisfies
\begin{equation}\label{eq:dy-var}
 \max_{\mathcal P}\sum_{[a,b]\in\mathcal P}|H_a-H_b|^2>B
\end{equation}
with probability $>1-\epsilon$. The partitions $\mathcal P$ here use only dyadic intervals of the integer block. For a fixed nondyadic point in $[0,1]$, the Brownian increments on the discarded siblings of its nested dyadic intervals are independent centered Gaussians with variances given by the lengths. If all normalized increments on the nested intervals had absolute value at most $C$, the sibling normalized increments would be bounded by $(1+\sqrt2)C$, a probability-zero event. Fubini then implies that the intervals with normalized absolute increment greater than $C$ cover almost all times. At sufficiently large finite depth the maximal such intervals cover more than half the length with probability as close to one as desired. Together with the leftover smallest intervals this gives a partition whose squared sum exceeds $C^2/2$. Stop Brownian motion on exit from $[-R,R]$, with the probability of exit as small as desired, and divide by $R$. Choose $C^2/(2R^2)>4B$. Each Brownian path piece on the smallest intervals can be generated from an independent uniform variable, which we order backwards. The conditional expectations of the bounded stopped terminal value are its reverse-time samples, by optional stopping. Convolution of the terminal value with product Fej\'er kernels preserves its bound and mean and gives $L^2$ convergence of all finitely many conditional expectations. Since the partition maximum is a continuous function of finitely many values, a sufficiently late convolution proves \eqref{eq:dy-var}.

Take independent finite blocks $b$ using \eqref{eq:dy-var} with $B=4^b$ and success probability at least $1/2$. Put $f=g=\sum_b2^{-b}h_b$, define $Z_i=\E(g\mid x_i,x_{i+1},\ldots)$, and put $D_i=Z_i-Z_{i+1}$. The series and its natural difference expansion converge uniformly, and $Z_i\to0$ uniformly. Every Fourier mode of $D_i$ uses coordinate $i$ nontrivially, and uses no earlier coordinate. Borel--Cantelli gives infinitely many blocks with a dyadic partition for which
$\sum_{[l,r]}|Z_{r+1}-Z_l|^2>1$ (the intervals index leaves inclusively).

Choose increasing integer centers $t_i$, with widely separated consecutive centers, and rotate coordinate $i$ through $\theta_i\in[2^{-t_i},2^{1-t_i}]$. Choose $1,\theta_1,\theta_2,\ldots$ rationally independent; this yields an ergodic rotation by the Fourier basis. By spacing the centers enough in each block, every mode $\nu$ of $D_i$ satisfies
$2^{-t_i-1}\le\|\nu\cdot\theta\|\le C_b2^{-t_i}$, with $C_b$ depending only on the polynomial of the block. Indeed the first active coordinate dominates all subsequent ones, and the whole phase can be kept below $1/2$. The geometric-sum estimate gives
\begin{align}
 \|A_N^T D_i-\one_{\{\log_2 N<t_i\}}D_i\|_\infty
 &\le C_b2^{-|\log_2 N-t_i|}, \label{eq:exp-rot}\\
 \|A_{2^{k+1}}^T D_i-A_{2^k}^T D_i\|_\infty
 &\le C_b2^{-|k-t_i|}. \notag
\end{align}
Enlarge $C_b$ as necessary, using the finite Fourier absolute sums. Let $Y_k$ keep the coordinates with $t_i\ge k$; its difference on $g$ is $-D_i$ at $k=t_i$ and zero otherwise.

Here are precise timing and summability choices. Let $m_b$ be the number of leaves and choose $R_b\ge20$ with $m_b C_b2^{-R_b}\le2^{-b}$. For each dyadic node $I=[l,r]$ of the block put $s_I=t_r-t_l$ and $d_I=s_I+8R_b$. Build the leaf positions recursively; at each fork put a gap $G$ between the children's closest centers so large that, for $D$ the larger child delay,
\[
 G\ge100(D+R_b),\qquad D^{1+1/b}(G-2R_b)^{-1/b}\le 2^{-b}/(4m_b).
\]
Use identical outside margins with $D$ the root delay, increasing them to separate adjacent blocks' margins. Translate the entire block so that $\psi$ exceeds the root delay plus two throughout its affected interval. For any chosen dyadic partition let $d(k)=d_I$ on $[t_l-R_b,t_r+R_b]$ for each selected $I$, interpolate linearly in the gaps and margins, and use zero elsewhere. A gap between selected nodes is governed by their least common ancestor, so the delay change is bounded by the larger child delay and the slope is less than $1/4$. The sum of increments to power $1+1/b$ on the block is less than $2^{-b}$. Set $N_k=\lfloor 2^{k-d(k)}\rfloor$. The log grows at least $3/4$ per step, has no initial delay, and rounding contributes a summable error $O(2^{-3k/4})$ (zero outside delayed intervals). This verifies all length restrictions.

On the window $|k-t_i|\le R_b$ for a leaf of the selected node $[l,r]$, the logarithm of $N_k$ lies in $[t_l-s_I-9R_b-1,t_l-7R_b]$. All centers before $l$ lie sufficiently far below this interval and all remaining centers above it; the gap bounds give distance at least $2R_b+R_{b(v)}+|v-l|-1$ for center $v$, where $b(v)$ is its block. Using \eqref{eq:exp-rot} and summing a geometric series gives $\|A_{N_k}^Tg-Z_l\|_\infty=O(2^{-2R_b})$, uniformly over partitions. For the martingale second factor, the contribution of this node up to a summable error is therefore
\begin{equation}\label{eq:stage}
 Z_l(Z_{r+1}-Z_l)
 =\tfrac12(Z_{r+1}^2-Z_l^2-|Z_{r+1}-Z_l|^2).
\end{equation}
For the dyadic second average, apply the second bound of \eqref{eq:exp-rot} to the increment of each $D_i$: discarding increments outside its own window costs $O(C_b2^{-R_b})$, and within that window replacing the first factor by $Z_l$ costs $O(C_b2^{-2R_b})$. Restoring the removed increment tail after replacement costs the same again, and the total increment sums to $-D_i$. Summing over all windows gives a finite error. Completed nodes give \eqref{eq:stage}; its first two squares telescope while the nonnegative squared losses diverge on the successful blocks. At any intermediate time an incomplete node is bounded by a partial endpoint product and one partial window, hence by a constant. This proves the full limit, not just a subsequence. The same example with first input identically one shows that $r=2$ cannot replace $r>2$: for the averaged second factor, sample the left edges of the windows, where its values differ from $Z_i$ by the summable errors from \eqref{eq:exp-rot}. This proves Theorem~\ref{thm:D}.

\begin{theorem}\label{thm:E}
For any aperiodic measure-preserving map on a standard probability space, with $\psi(k)\to\infty$, there is a dense $G_\delta$ in real $L^\infty$ such that for every $f$ in it and almost every point one can choose a single increasing sequence as in \eqref{eq:width} and with the successive-ratio estimates of Theorem~\ref{thm:D}, for which the sums with $g=f$ and $V_k=A_{2^k}^Tf$ have $\limsup P=+\infty$ and $\liminf P=-\infty$. Requiring $N_k\le2^k$ still allows $\liminf P=-\infty$. On a compact metric probability space the same residual assertions hold in the real continuous functions.
\end{theorem}
\begin{proof}
Use one finite rotation block above, with success probability $>1-\epsilon/3$ and squared variation threshold $B$. For each partition, use both the delay and its negative (advance), zero at the endpoints of a protected finite time interval $[a,b]$. With advancement the log-length on a selected node's windows lies between $t_r+7R-1$ and $t_r+s_I+9R$, so its first factor approximates $Z_{r+1}$; the last term in \eqref{eq:stage} changes to the positive sign. Enlarge $R$ to make the total window error $<1$ for either choice. At fixed $j\ge2$, increase the gaps so that the ratio error sum to power $1+1/j$ is $<2^{-j}$, then translate the interval far enough right to accommodate rounding and $\psi$. Width and maximum delay are independent of this translation, though rotation angles are chosen after translation. The baseline sum on $[a,b]$ is half an endpoint-square difference minus half the squared increments; the latter has bounded expectation by the scalar average estimate. Thus, increasing $B$ as a function of $D$ and $\epsilon$, the signed deviations $L_N(h)$ from the baseline exceed $D$ and fall below $-D$, respectively, on a set of measure $>1-\epsilon$.

For each $j$ let $\mathcal O_j$ assert that there is such a finite interval with $a\ge j$, for which both deviations exceed height $j$ in the appropriate direction at a set of measure $>1-2^{-j}$. There are finitely many candidate words for each fixed interval, and strict inequalities show that $\mathcal O_j$ is open in the sup norm. To see density at $f_0$, use the finite pattern with $D=(j+3)/\delta^2$ and $\epsilon=2^{-j}/10$. Take the translated interval far enough that, on a set of measure $1-\epsilon$, all the relevant averages of $f_0$ are within $\rho$ of its Birkhoff limit. For $f_0+\delta w$ with $\|w\|_\infty\le1$, after subtracting $\delta^2L_N(w)$ the two cross terms and background term are bounded in sum by $(b-a)(8\delta\rho+4\rho^2)<1$. Width was fixed before translating, so $\rho$ can be chosen before using Birkhoff.

We explain the needed forward tower without invertibility. For any $m$ use a countable separating family to cover almost every point by sets $B_i$ whose first $m$ inverse images are disjoint: separate the first $m$ distinct orbit points by disjoint sets in a countable algebra and intersect their shifted inverse images. The sets $\bigcup_{l\ge0}T^{-l}B_i$ are invariant mod zero; disjointize them, and on each piece retain its corresponding $B_i$. Their union $B$ is visited by almost every forward orbit and has measure at most $1/m$. If $\tau$ is its first entrance time, let $A=\{K\le\tau<\infty,\ \tau=0\bmod K\}$. Then $A,T^{-1}A,\ldots,T^{-(K-1)}A$ are disjoint and cover $\{\tau\ge K\}$, missing at most $K/m$ of the space. Choose $K$ so the greatest required averaging length $H$ satisfies $H/K<\epsilon$, and $m$ so the uncovered measure is below $\epsilon$. On the ordered tower levels put the finite orbit of the rotation model for one starting point, and zero elsewhere. The first $H$ forward iterations agree with the model except on the top $H$ levels and off the tower. Averaging over the starting point yields some model orbit giving success at measure at least $1-3\epsilon$. This proves density for measurable $w$. For continuous $w$, use Lusin and Tietze with equality off a set of measure $\epsilon/H$, preserving the bound; the first $H$ iterates avoid the discarded set except on a set of measure at most $\epsilon$.

Apply Baire and then Borel--Cantelli to one witness interval per $j$ for the given $f$. On almost every point every sufficiently large $j$ allows both signed choices. Recursively choose subsequent disjoint witness intervals with an index $j$ larger than the previously accumulated deviation plus the desired next height, and alternate signs. Use baseline lengths outside them. The endpoint identities permit one increasing sequence; the ratio errors are summable in every power $u>1$ because the pattern errors are summable at exponents $1+1/j$ and eventually their individual magnitudes are below one. Since the baseline converges, this proves both oscillations. Choosing just delays gives the indicated one-sided variant.
\end{proof}

\section{Noncommuting systems and critical weights}\label{sec:nc}
\begin{theorem}\label{thm:F}
There exist two conjugate dyadic adding machines $T,S$, a reverse filtration $Y$, and a real continuous $f$ bounded by one such that, for $U_k=A_{\lfloor a^k\rfloor}^Tf$ and either $V_k=A_{\lfloor c^k\rfloor}^Sf$ or $V_k=Y_k f$, one has $P\to-\infty$ and $Q\to+\infty$. This holds on a common full-measure set for all $a,c>1$, uniformly over compact parameter sets.
\end{theorem}
\begin{theorem}\label{thm:G}
Let $w_k$ be a finite-valued nonnegative nonincreasing deterministic sequence. In each factor allow either a reverse conditional expectation or a fixed nondecreasing sequence of ergodic averaging lengths, without any cross-commutation. The two sums with every summand multiplied by $w_k$ converge almost surely for all $L^2$ inputs in all these systems if and only if $B(w)=\sup_k w_k\log(k+2)<\infty$. For $B(w)<\infty$, both sums satisfy $\|W\|_s\lesssim_{p,q}B(w)\|f\|_p\|g\|_q$ whenever $1<p,q<\infty$, $1/s=1/p+1/q$, and converge in $L^s$. Necessity holds already for dyadic lengths and one bounded continuous input used twice. Without weights, the worst finite-horizon maximal $L^2\times L^2\to L^1$ norm for $H$ dyadic steps is of order $\log(H+2)$.
\end{theorem}

\subsection{A finite noncommuting block}
For odd $n$, take the orthogonal circulant matrix
\[
 Q_{ij}=n^{-1}+\frac2n\sum_{\nu=1}^{(n-1)/2}\sin(2\pi\nu(i-j)/n).
\]
Indeed its Fourier multipliers are $1$ on constants and $\pm i$ on conjugate pairs. Let $X_i$ be independent standard Gaussians, $Y=Q^\top X$, and $Z=n^{-1/2}\sum_i X_i=n^{-1/2}\sum_jY_j$. Set $F_j=n^{-1/2}\sum_{i\ge j}X_i$, $G_j=n^{-1/2}\sum_{i\ge j}Y_i$ and $L_m=\sum_{j\le m}F_j(G_{j+1}-G_j)$. Then
\[
 \E L_m=-n^{-1}\sum_{j\le m}\sum_{i\ge j}Q_{ij},\qquad
 \E L_n\le-c\log n .
\]
In fact the sine part for $d=i-j>0$ is $n^{-1}\cot(\pi d/2n)$ for odd $d$ and $-n^{-1}\tan(\pi d/2n)$ for even $d$. Up to $d=(n-1)/2$ each odd term is at least $1/n$ and of order at least $1/d$, and each even term is at least $-1/n$. The full sine list is antisymmetric; longer prefixes equal their complementary short prefixes. Thus every step of $\E L_m$ is nonpositive, and for a positive fraction of the steps the corresponding prefix has sum of order at least $\log n$.

An increment consisting of $d$ consecutive summands, centered by its expectation, is a Gaussian quadratic form with symmetric coefficient matrix of Frobenius norm at most $\sqrt{d/n}$: its unsymmetrized matrix is an orthogonal factor times a triangular matrix with $d$ columns and entries of magnitude at most $1/n$. Diagonalization and the fourth-moment expansion bound its $L^4$ norm by $C\sqrt{d/n}$. Pad the sequence to a power of two. The maximum over dyadic increments at depth $\ell$ has $L^4$ norm $O(2^{-\ell/4})$; each prefix is a sum of at most one interval per depth. Hence
\begin{equation}\label{eq:gauss}
 \left\|\max_m|L_m-\E L_m|\right\|_4\lesssim1.
\end{equation}
For any two reverse martingales with terminal inputs $u,v$, their $n$-step paraproduct's maximal $L^1$ norm is bounded by $C\log(2n)\|u\|_2\|v\|_2$. To prove this, expand the first trajectory as its initial value plus preceding increments and assign each pair $i<j$ to the least dyadic node containing them both. Its contribution is the total left increment times a right partial increment. At a given depth Cauchy--Schwarz, orthogonality within either trajectory, and Doob for the right maximum give the estimate without a log; sum over depths. The initial term follows from maximal and H\"older. Therefore clipping $Z$ at height $R$ in both martingales changes their prefix sums in maximal $L^1$ by at most $C\log(2n)\|Z-\operatorname{clip}_R Z\|_2$.

We next obtain a block of equally likely bits. Quantize each standardized normal via the first $d$ binary digits of its distribution function. The first array and the second array separately have the uniform law on $D=2^{nd}$ labels. Let $h$ be conditional expectation of $\operatorname{clip}_R Z$ given all first labels; it is mean zero and bounded by $R$. For fixed $n$, as $d\to\infty$ the $L^2$ errors of $h$ and all tail projections in both label systems go to zero by martingale convergence, so the maximal error of the finite prefix sums goes to zero in $L^1$. Multiply the joint probability matrix by $D$, making it doubly stochastic, and approximate it by an average of $2^e$ permutation matrices. Equivalently round each entry of the scaled matrix $2^e D\,p_{xy}$ down and complete its row- and column-deficits using nonnegative integer entries; the resulting integer matrix decomposes into $2^e$ permutation matrices by perfect matchings of its regular bipartite multigraph. The total variation in the joint law, in $\ell^1$ convention, is at most $2D/2^e$. An independent auxiliary $e$-bit label $s$ thus selects a permutation $\pi_s$ of the array. The two complete coordinate systems are linked by a finite bijection, with $s$ the same auxiliary label on both sides. In either system its tail martingale omits $s$. The rounded joint law leaves all tail marginals fixed. In particular every conditional tail mean changes in $L^1$ by at most $R$ times the probability-matrix $\ell^1$ error. Consequently, for any prescribed $\eta>0$, finite parameters can be chosen so the prefix sums $\widetilde L_m$ of the tail martingales satisfy
\begin{equation}\label{eq:round}
 \E\max_m|\widetilde L_m-\E L_m|
 \lesssim 1+\log(2n)\|Z-\operatorname{clip}_R Z\|_2+\eta .
\end{equation}

We will also need a quantitative version: for $n\ge R^2+3$, $d=\lceil20\log_2 n\rceil$ and $e=nd+\lceil20\log_2n\rceil$ suffice for $\eta=O(1)$. Indeed the normal quantile clipped at height $n$ has total variation $2n$ and its averaged dyadic quantization incurs $L^1$ error at most $2n2^{-d}$. The omitted tail is $O(e^{-n^2/2})$. Lipschitz clipping of the normalized sum gives total $O(n^{3/2}2^{-d}+\sqrt n e^{-n^2/2})$ on either side. Conditional expectations are contractions; when comparing the exact and quantized second tails, temporarily approximate by a function of the full second array of quantized values. Its projection to the exact tail equals its projection to the quantized tail by coordinate independence. The maximal sum costs at most $O(nR)$ times these errors. Rounding the coupling costs $O(nR^2 D/2^e)$, including change of the original joint measure and of the tail means. This proves the assertion with $O(n\log n)$ bits.

\subsection{Spacing the blocks and realizing them by adding machines}
For block $b$ let $R_b=b+10$, $\alpha_b=2^{-b}/R_b$, and take odd $n_b$ with $\log n_b$ between $\alpha_b^{-2}$ and $\alpha_b^{-2}+1$. Use independent rounded blocks and $f=\sum_b\alpha_b h_b$. This is continuous, bounded by one, and the sum over $b$ of $\alpha_b^2$ times the right side of \eqref{eq:round} is finite by Gaussian tails. Within each block arrange the active digits, from low to high, as auxiliary, $Y_1,X_1,\ldots,Y_n,X_n$. In the first representation the $X$-locations contain the first labels and the $Y$-locations unused independent labels $z$. In the second representation change $(s,z,x)$ to $(s,\pi_s(x),z)$ in these grouped locations. All gaps are unchanged. The product map $\Phi$ is a measure-preserving homeomorphism; take $T$ to be ordinary binary addition and $S=\Phi^{-1}T\Phi$. Each is individually ergodic by transitive action on the finite initial digits.

In the ideal digit-forgetting trajectory, the first factor at the instant the second side forgets $Y_j$ equals its block tail $\widetilde F_j$ plus the future block sum. Thus the main contribution in a block is $\alpha_b^2\widetilde L_m$. The auxiliary step costs at most $2\alpha_b^2R_b^2$, and future blocks contribute only a constant times the telescoping second-factor increments, with absolute cost bounded by $2\cdot 4^{-b}$ at every partial cutoff. Earlier blocks have mean zero. By \eqref{eq:round} and the monotone deterministic negative drift, the ideal sums tend to $-\infty$ even at intermediate times.

We justify replacement by actual averages. For one digit of width $d$ starting at bit $t$, let $D$ be the trajectory jump with opposite sign (value before forgetting minus value after), so $|D|\le2$, it is independent of lower digits, and has zero mean in this digit given the upper digits. For the adding machine define
\[
 e_D(u)=\sup_{2^u\le m<2^{u+1}}|A_mD-\one_{\{u<t\}}D|.
\]
Then $\|e_D(u)\|_1$ is bounded by $C2^{u-t}$ for $u<t$, by $C$ for $t\le u<t+d$, and by $C2^{t+d-u}$ for $u\ge t+d$. For the first bound, a carry to bit $t$ within the entire time range has probability at most $2^{u+1-t}$. For the last, every full aligned interval of length $2^{t+d}$ sums to zero, and only two end pieces remain; in fact this bound is uniform.

Order all active digits by $i$, denote width $d_i$, start $t_i$, put $r_i=i+10$, $l_i=d_i+2r_i+1$, $L_i=i+10+\lceil\log_2 l_i\rceil$. By recursion take $t_i/(8i^2)$ larger than all previous endpoints plus $2(d_i+2r_i)+2L_i+i$, and $t_{i+1}\ge8i^2t_i+2L_i+i$. Let $U^{(i)}$ be the ideal first factor when it has forgotten precisely the earlier first digits. Uniformly over $\lfloor\log_2m\rfloor\in[t_i/(4i^2),4i^2t_i]$, the difference $|A_m^Tf-U^{(i)}|$ is bounded by a random variable $B_i$ with $\|B_i\|_1\lesssim2^{-L_i}$. This follows from the late-side estimate for each earlier digit and the early-side estimate for every later digit, summing in $u$ and using that earlier endpoints and later starts are distinct integers. In particular $\sum_i l_i B_i<\infty$ almost surely. The expansion into digit differences converges uniformly: the unfinished tail of any one block is bounded by $2^{-b}$, and the full future blocks have summable sup norms.

For $V=Y_kf$ use the reverse field obtained by forgetting second digits with $t_i<k$; only $k=t_i$ contributes. For the average model fix an integer $J\ge2$ and restrict $\log_2 a,\log_2 c$ to $[1/J,J]$. Write $u_k=\lfloor k\log_2 c\rfloor=\lfloor\log_2\lfloor c^k\rfloor\rfloor$. The window $t_i-r_i\le u_k\le t_i+d_i+r_i$ has at most $(J+1)l_i$ steps and, for all sufficiently large $i$, the first log-index is in the range for $B_i$. The cost of freezing the first factor in all windows is finite uniformly in $a,c$. Outside a digit's window both adjacent indices are on the same side of its ideal jump (apart from finitely many initial digits). Each integer index is visited at most $J+1$ times and each gap in indices is at most $J+1$. The expected absolute cost of the discarded increments is at most $C_J2^{-r_i}$ by the same early and late estimates, hence sums over $i$ almost surely. Restoring these increments after freezing the first factor converts each completed window into exactly the ideal jump, since the actual digit averages start at $D_i$ and tend to zero. An unfinished window is bounded by its two endpoint values. For fixed $J$ the minimum completed-window index tends to infinity uniformly over the parameters. Intersect the full-measure sets for the countably many $J$. This proves Theorem~\ref{thm:F}, including the assertion for $Q$ by the product rule.

\subsection{Sufficiency of the weight bound}
The scalar inequality \eqref{eq:fr}, for martingales and for the compared averages, holds with a fractional interval packing: replace the sum by $\sum_I\lambda_I W(Z|_I)^2$, where $\lambda_I\ge0$ and $\sum_{I\ni k}\lambda_I\le1$ at every increment $k$. In the martingale proof at $u=2$ each squared difference is counted with total weight at most one. The overshoot at a single step is still at most its absolute size, and the full-variation upper bound for the weighted square sum follows by Minkowski applied step by step. Thus the stopping proof and endpoint decomposition are unchanged. In the averaging comparison at fixed depth, each constant block furnishes left and right endpoints only through differences crossing its entry or exit increment. Each boundary's total packing weight is at most one, so the squared estimate following \eqref{eq:sq} is unchanged. Transfer one factor at a time.

Put $L_j=2^{2^j}$ and partition the time axis after the first two steps into $I_j=[L_j,L_{j+1}]$. Pad each interval's increments by zeros to length $L_{j+1}$ and form its dyadic tree. Expanding the first factor as its initial value plus preceding increments, the $W$ of the unweighted paraproduct within $I_j$ is at most
\[
 U^* W(V|_{I_j})+\sum_{\nu} W(U|_{\nu_L})W(V|_{\nu_R}).
\]
Indeed each ordered pair of increments is assigned to its least common node, with first on left and second on right; here $\nu_L,\nu_R$ are the child time intervals. Monotone weights write the weighted partial sum as a positive combination of unweighted sums truncated at prefixes, with total coefficient $w_{L_j}\lesssim B(w)2^{-j}$. This multiplies the preceding bound by that factor. The initial terms sum to $O(B(w)U^*W(V))$. For the other terms give each child interval weight $2^{-j-1}$ and truncate padded blocks back to $I_j$ (constant extension does not change $W$). The depth is $2^{j+1}$ and each increment belongs to at most one interval at each depth, so both families satisfy the fractional packing inequality. Cauchy--Schwarz over all nodes and H\"older in space give the claimed strong bound. The product rule for $Q^w$ follows by Abel summation of the product trajectory, whose $W$ is bounded by $U^*W(V)+V^*W(U)$; the coefficient cost is at most $w_0$. Finite $W$ gives the Cauchy property and an integrable maximal bound. This proves sufficiency.

\subsection{Necessity and the finite horizon}
When $B(w)=\infty$, select successive record times $H_b$ of $w_H\log(H+2)$, with $H_b>4H_{b-1}$. On $[H_b/2,H_b]$ the weights lie between $w_{H_b}$ and $2w_{H_b}$ for large $b$: the upper bound is the record property and the lower is monotonicity. Set $R_b=b+10$, take $n_b$ the largest odd integer at most $\sqrt{H_b}$, and take $\alpha_b=(w_{H_b}\log n_b)^{-1/2}$. Records can be chosen so large that $n_b\ge R_b^2+3$ and $\alpha_bR_b\le2^{-b}$. Place the rounded block's active digits in $[\lceil H_b/2\rceil,H_b)$, in the same order as before, with gaps and external margins at least $6r_b$, where $r_b=\lceil20\log_2 H_b\rceil$. The bit bound gives total needed space $O(\sqrt{H_b}\log H_b)$. Use windows enlarged by $r_b$ at either end of each digit, and keep the same two conjugate machines.

In the ideal trajectory, weight the jump of digit $i$ by $w_{t_i}$. Abel summation bounds the maximal centered error within block $b$ by $2w_{H_b}\alpha_b^2\max_m|\widetilde L_m-\E L_m|$. Its expectation is $O(1/\log n_b+\|Z-\operatorname{clip}_{R_b} Z\|_2)$, summable because $1/\log n_b\le w_0\,4^{-b}/R_b^2$. The deterministic drift of every main step is nonpositive and each completed block decreases the sum by at least $cw_{H_b}\alpha_b^2\log n_b=c$. The auxiliary and future-block errors are summable as before with an extra factor $O(w_0)$, using Abel summation for the latter. Thus the ideal sum has the desired full limit.

For dyadic averages, on each second-factor window the first factor differs from its ideal frozen value in $L^1$ by $O(2^{-4r_b})$, using digit distances and the previous carry and end-piece bounds. The total window length in block $b$ is at most $H_b$. The discarded second-factor increments outside their own windows have total expected cost $O(w_0(n_b+1)2^{-r_b})$. Both estimates are summable. Inside each window changing the weights to $w_{t_i}$ costs at most a constant times the weight drop across that window by Abel and the uniform bound on partial increments of the digit. The windows are disjoint, so this cost is at most $O(w_0)$. After freezing and restoring tails the window gives its exact ideal jump; partial windows remain bounded. If the second factor is a reverse filtration its tail cost is zero. Both conditional expectations alone yield the ideal sums directly by forgetting digits at their designated times. Hence the weighted $P$ diverges to $-\infty$, while $P^w+Q^w$ stays bounded by monotone Abel summation against the bounded product trajectory. This proves necessity.

Finally take $w_k=\one_{\{k<H\}}$ for the finite-horizon upper bound. For the lower bound take one block with $n$ of order $\sqrt H$, amplitude $1/R$, and $R$ a sufficiently large fixed constant. In \eqref{eq:round} the coefficient of $\log n$ in the clipping error can be made less than half the coefficient of the negative drift. The other costs are bounded uniformly by the same gap construction with $r=\lceil20\log_2H\rceil$ and by the auxiliary estimate. Therefore $-\E P_H\gtrsim\log H$, with both inputs of $L^2$ norm at most one and using actual dyadic averages of conjugate adding machines. This closes Theorem~\ref{thm:G}.

\noindent AI tools used: ChatGPT
\end{document}